\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\@maketitle}{\global\topskip42\p@}{\global\topskip22\p@}{}{}
\makeatother
\usepackage{lmodern,amssymb,mathtools,booktabs,tabularx,array,enumitem,needspace,microtype,tikz,xurl}
\usepackage[textwidth=157mm,textheight=239mm,centering]{geometry}
\usetikzlibrary{arrows.meta,calc,positioning,backgrounds}
\definecolor{ink}{HTML}{173B59}
\definecolor{sea}{HTML}{00726B}
\definecolor{rust}{HTML}{A13B1D}
\definecolor{mist}{HTML}{E8F3F4}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=ink,linktoc=all,bookmarksnumbered=true]{hyperref}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}

\newcommand{\result}[2]{\hyperref[#1]{#2~\ref*{#1}}}
\newcommand{\resultproof}[1]{\hyperref[#1]{\textit{proof}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\panel}[1]{{\sffamily\bfseries\color{ink}#1}}
\newcommand{\figcap}[2]{\par\smallskip\refstepcounter{figure}\label{#1}\noindent\small\textsc{Figure \thefigure.} #2\par}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\code}[1]{\nolinkurl{#1}}
\newcommand{\cstar}{1+\sqrt2}

\DeclareMathOperator{\var}{var}
\DeclareMathOperator{\depth}{depth}

\title[Fair resolution and repeated pivots]{Repeated pivots and Kunisky's\\ effective-depth conjecture}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Repeated pivots and Kunisky's effective-depth conjecture},pdfsubject={Fair resolution and repeated pivots},pdfkeywords={Fair resolution and repeated pivots}}
\begin{document}
\begin{abstract}
A resolution proof on three variables gives an effective-depth certificate larger than $61/25$, disproving the universal $1+\sqrt2$ bound in Kunisky's Conjecture~4.4. For all full clauses on $n$ variables the fair certificate has supremum $\sqrt2$, $3/\sqrt2$ and $n+1$ for $n=1$, $n=2$ and $n\ge3$, respectively. Routing one uniform assignment through the same proof always gives the optimum $(n+1)2^{-n/2}$. We bound the gap by the mean number of repeated queries and realize every rational dual vector by changing the transition probabilities on a fixed proof containing all inputs.
\end{abstract}
\maketitle
\begingroup\small
\tableofcontents
\par\removelastskip
\endgroup
\smallskip
\begin{center}
\textsc{Table of results}\par\smallskip
\begingroup\small\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.264\linewidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{.205\linewidth}@{}}
\toprule
\panel{Hypotheses}&\panel{Conclusion}&\panel{Result / proof}\\
\midrule
Eight full clauses & A finite violation with certificate $>61/25$ & \result{thm:counterexample}{Thm.}, \resultproof{pr:finite}\\
All full clauses, $n\ge3$ & Fair mass tends to one on any chosen clause & \result{thm:concentration}{Thm.}, \resultproof{pr:concentration}\\
One assignment & Uniform law on all full clauses & \result{thm:routing}{Thm.}, \resultproof{pr:routing}\\
Mean repeat count $b$ & Loss at most $2^{b/2}$ on the full formula & \result{prop:repeats}{Prop.}\\
\bottomrule
\end{tabularx}
\endgroup
\end{center}
\medskip
\noindent\begin{minipage}{\linewidth}\centering

\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\node at (3.45,3.85) {\panel{A repeated pivot}};
\node[fill=mist,rounded corners] (q) at (3.45,3.12) {$\{x_1,x_2\}$};
\node (l) at (1.33,1.96) {$\{x_1,x_2,x_3\}$};
\node[fill=mist,rounded corners] (r) at (5.36,1.96) {$\{\neg x_3\}$};
\node (x) at (3.44,.6) {$\{\neg x_1,\neg x_3\}$};
\node (y) at (6.95,.6) {$\{x_1\}$};
\draw[ink,->] (q)--(l);
\node[ink,font=\footnotesize] at (1.32,2.85) {$X_3=-1$};
\draw[ink,->,thick] (q)--(r);
\node[ink,font=\footnotesize] at (5.54,2.85) {$X_3=1$};
\draw[rust,dashed,->,very thick] (r)--(x);
\node[rust,font=\footnotesize] at (3.56,1.51) {$X_1=1$};
\draw[sea,->,very thick] (r)--(y);
\node[sea,font=\footnotesize] at (7.02,1.51) {$X_1=-1$};
\node[rust] at (3.44,.11) {\footnotesize inconsistent};
\node[sea] at (6.95,.11) {\footnotesize consistent};
\node at (11.5,3.85) {\panel{The same proof on three variables}};
\foreach \t/\u/\v in {0/+++/3.96422529,1/{++{-}}/0.01599932,2/{+{-}+}/0.01133013,3/{+{-}{-}}/0.00844526}{
 \node[anchor=east] at (10.22,{3.07-.66*\t}) {$\pm(\u)$};
 \fill[sea] (10.37,{3.08-.66*\t}) rectangle (11.37,{3.25-.66*\t});
 \pgfmathsetmacro{\barlen}{\v}
 \fill[rust] (10.37,{2.88-.66*\t}) rectangle ({10.37+\barlen},{3.05-.66*\t});
}
\node at (11.7,.37) {\footnotesize\textcolor{sea}{one assignment}\quad \textcolor{rust}{fresh coins}};
\end{tikzpicture}
\figcap{fig:repeated-pivot}{The path reaches $\{x_1,x_2\}$ with $X_1=X_2=-1$. The right premise forgets $x_1$. A fresh coin can reverse its value. The bars give the mass of each sign pair in the proof $S_{22}$, combining a clause and its sign reversal. Together the two homogeneous clauses receive over $99\%$ of the fair mass.}
\end{minipage}\par\clearpage

\section{One proof, two laws}
A resolution refutation can be read backwards. Start at the empty clause, choose one premise of each inference and stop at an input clause. There are two natural ways to make the choices. Toss a fresh fair coin at every pivot, or use one random truth assignment and always follow the premise it falsifies. The first rule forgets what it did when a variable reappears. Figure~\ref{fig:repeated-pivot} shows the consequence.

Kunisky~\cite[Section 4.4, equations (38)--(41)]{Kunisky2021} proposed using the first law to certify a bound in a column-normalization problem. His Conjecture~4.4 quantifies over \emph{every} resolution refutation. On the formula $\mathcal F_n$ of all $2^n$ full clauses the second rule always gives the optimum. The first can lose a factor arbitrarily close to $2^{n/2}$ for $n\ge3$.

Zhang~\cite[Sections 2--4]{Zhang} has also disproved the universal assertion on this formula, obtaining the supremum $n+1$ and density of the fair laws in the probability simplex for $n\ge3$. Here we give a two-target witness on three variables, determine the two exceptional suprema, and quantify the cost of repeated queries. The counterexample concerns the choice of dual vector in a proposed bound for unsatisfiable matrices. It gives no increase in a discrepancy lower bound.

\section{The effective-depth certificate}\label{sup:resolution}
Let $F$ be a finite set of nontautological clauses on variables $x_1,\ldots,x_n$. A clause contains at most one literal on each variable. We allow the empty clause and write $\var(C)$ for its variable set. Throughout, $F$ is unsatisfiable.

Fair routing is defined on finite rooted binary resolution trees. A finite acyclic proof graph represents its tree unfolding. Shared vertices are also used directly for the flow construction in Section~\ref{sec:flows}. Its leaves are input clauses, its root is the empty clause, and every internal inference has the form
\begin{equation}\label{eq:resolution}
 \frac{\{x_j\}\cup A\qquad\{\neg x_j\}\cup B}{A\cup B},
\end{equation}
where neither $A$ nor $B$ contains $x_j$ or $\neg x_j$, and $A\cup B$ is non-tautological. Repeated input clauses are allowed as distinct leaves. These are ordinary resolution inferences. Our constructions use no weakening rule.

For a refutation $T$ of $F$, choose either child with probability $1/2$ independently at each step from the root. The resulting input-clause law, $p_C=2^{-d(C)}$ in the effective-depth notation of \cite[equation (38)]{Kunisky2021}, is
\begin{equation}\label{eq:fair}
 p_C(T)=\sum_{\substack{\ell\text{ leaf of }T\\\ell\text{ labelled }C}}2^{-\depth(\ell)}.
\end{equation}
Put $\partial j=\{C\in F:x_j\in C\text{ or }\neg x_j\in C\}$ and
\begin{equation}\label{eq:certificate}
 J_F(p)=\frac{1+\sum_{j=1}^n\sqrt{\sum_{C\in\partial j}p_C}}
                   {\sum_{C\in F}\sqrt{p_C}}.
\end{equation}
The constant term comes from an auxiliary column present in every row. To recall its role, give column $0$ positive signs and give each ordinary entry the sign $s_{Cj}$ of the corresponding literal. For a signing $\sigma$, the assignment $X_j=-\sigma_0\sigma_j$ falsifies some input clause $C$. In that row $s_{Cj}\sigma_j=\sigma_0$, so every active entry has the same signed response. Its absolute response equals the sum of its entry magnitudes.

Write $\Delta_F=\{\mu\ge0:\sum_C\mu_C=1\}$. The optimized minimum row sum is
\begin{equation}\label{eq:normalization-duality}
\begin{split}
 G(F)&=\max_{\substack{a_{Cj}\ge0\\\sum_Ca_{Cj}^2\le1\ (0\le j\le n)}}
            \min_C\sum_{j\in\{0\}\cup\var(C)}a_{Cj}\\
 &=\min_{\mu\in\Delta_F}D_F(\mu),\qquad
 D_F(\mu)=\norm\mu_2+\sum_{j=1}^n\norm{\mu|_{\partial j}}_2.
\end{split}
\end{equation}
Here $a_{Cj}=0$ outside the indicated support. For the duality, express the minimum row sum as a minimum over $\Delta_F$, interchange the two extrema by finite-dimensional minimax, and maximize separately over each column ball. Each column contributes its Euclidean norm. This is Kunisky's normalization problem~\cite[Lemma~4.2]{Kunisky2021}.

A clause law $p$ determines the dual vector
\begin{equation}\label{eq:rootweights}
 \mu_C=\frac{\sqrt{p_C}}{\sum_D\sqrt{p_D}}.
\end{equation}
Substitution of \eqref{eq:rootweights} gives exactly
\begin{equation}\label{eq:dualJ}
 D_F(\mu)=J_F(p).
\end{equation}
Thus $G(F)\le J_F(p)$ for every clause law. A large value of $J_F(p)$ means that this particular law gives a large upper certificate. The intrinsic value $G(F)$ still minimizes over all laws. Conjecture~4.4 of \cite{Kunisky2021} asserts $J_F(p(T))<\cstar$ for every unsatisfiable $F$ and every resolution refutation $T$.

Write
\begin{equation}\label{eq:fullformula}
 \mathcal F_n=\left\{\{s_1x_1,\ldots,s_nx_n\}:s\in\{-1,1\}^n\right\},
\end{equation}
where $-x_j$ denotes $\neg x_j$. Every assignment falsifies exactly one clause of $\mathcal F_n$, so $\mathcal F_n$ is minimally unsatisfiable. Each variable is present in every clause. Hence
\begin{equation}\label{eq:fullJ}
 J_{\mathcal F_n}(p)=\frac{n+1}{\sum_C\sqrt{p_C}}.
\end{equation}

\subsection{The full-clause reference value}\label{sec:intrinsic}
\begin{proposition}\label{prop:fulloptimum}
For the full-clause formula $\mathcal F_n$, with $m=2^n$,
\[
 G(\mathcal F_n)=\frac{n+1}{\sqrt m}.
\]
The uniform dual vector $\mu_C=1/m$ is optimal. The signed matrix obtained by giving every permitted entry magnitude $1/\sqrt m$ is column normalized and has this minimum row sum. Every signing has maximum absolute row response exactly $(n+1)/\sqrt m$, so the discrepancy has that value.
\end{proposition}
\begin{proof}
All $n+1$ columns of the support are full. For any feasible magnitudes,
\begin{align*}
 \min_C\sum_{j=0}^n a_{Cj}
 &\le\frac1m\sum_{j=0}^n\sum_Ca_{Cj}
 \le\frac1m\sum_{j=0}^n\sqrt m
       \left(\sum_Ca_{Cj}^2\right)^{1/2}
 \le\frac{n+1}{\sqrt m}.
\end{align*}
Uniform magnitudes attain every inequality. On the dual side,
\[
 D_{\mathcal F_n}(\mu)=(n+1)\norm{\mu}_2\ge\frac{n+1}{\sqrt m},
\]
with equality at the uniform vector.

Give column $0$ positive signs and let the other column signs in row $C_s$ be $s_1,\ldots,s_n$. For any $\sigma\in\{-1,1\}^{n+1}$, choose $s_j=\sigma_0\sigma_j$. The corresponding row response is
\[
 \frac{\sigma_0+\sum_js_j\sigma_j}{\sqrt m}
 =\frac{(n+1)\sigma_0}{\sqrt m}.
\]
Every row response has magnitude at most its row sum $(n+1)/\sqrt m$, so this proves the discrepancy assertion for the stated uniform matrix.
\end{proof}

\begin{theorem}\label{thm:main}
Let $T$ range over finite ordinary resolution refutations of $\mathcal F_n$ whose clause labels are non-tautological.
Then
\[
 \sup_T J_{\mathcal F_n}(p(T))=
 \begin{cases}
 \sqrt2,&n=1,\\
 3/\sqrt2,&n=2,\\
 n+1,&n\ge3.
 \end{cases}
\]
For every $n\ge3$ and every prescribed $C_*\in\mathcal F_n$, there is an explicit sequence of such refutations with $p_{C_*}\to1$. Meanwhile,
\[
 G(\mathcal F_n)=\frac{n+1}{2^{n/2}}.
\]
In particular, the ratio between the proof-derived certificate and the optimal normalization value has supremum $2^{n/2}$ for every $n\ge3$.
\end{theorem}

Section~\ref{sec:small} gives a three-variable counterexample using an integer inequality. Section~\ref{sec:concentration} proves the unrestricted concentration statement, and Section~\ref{app:lowdim} treats the two exceptional dimensions.

\section{A finite three-variable counterexample}\label{sec:small}
The first construction repeatedly either extends a homogeneous clause or returns to a single literal of the opposite sign. The two homogeneous full clauses are absorbing. This already creates enough concentration to exceed the proposed bound on three variables.

For any proper clause $C$ on $n$ variables, meaning $|C|<n$, let $j(C)$ be the least missing variable. The \emph{completion} of $C$ is the ordinary resolution proof obtained from the two completions of
\[
 C\cup\{x_{j(C)}\},\qquad C\cup\{\neg x_{j(C)}\}.
\]
A full clause is already an input leaf. The completion proves $C$ from $\mathcal F_n$. Its fair law is uniform on the $2^{n-|C|}$ full clauses extending $C$.

Call a clause homogeneous if all its literals have the same sign. For a homogeneous proper $C$, let $e(C)\in\{-1,1\}$ be that sign, taking $e(\varnothing)=1$. Define a proof $S_t(C)$ recursively. At $t=0$, use completion. At a full clause, use its input leaf. In all other cases use the two premises
\begin{equation}\label{eq:symmetric-rule}
 C\cup\{e(C)x_{j(C)}\},\qquad \{-e(C)x_{j(C)}\},
\end{equation}
with their recursively constructed proofs at parameter $t-1$. Their resolvent is exactly $C$.

The singleton premise in \eqref{eq:symmetric-rule} explains how repeated queries arise. The variables of $C$ are absent from this premise and can be queried again later. Figure~\ref{fig:repeated-pivot} shows both premises at two consecutive steps: the resolution inferences remain valid, while the fair path can require incompatible values of $x_1$.
\begin{lemma}\label{lem:symmetricvalid}
For every $n\ge1$, $t\ge0$, and homogeneous $C$, the construction $S_t(C)$ is a finite ordinary resolution proof of $C$ from $\mathcal F_n$.
\end{lemma}
\begin{proof}
Every use of \eqref{eq:symmetric-rule} decreases $t$. Once $t=0$, each completion step increases the clause width by one. All branches therefore terminate at full input clauses. The two literals on the pivot are complementary, and deleting them leaves $C$ and the empty set. Thus every inference has precisely the form \eqref{eq:resolution}.
\end{proof}

Successive choices of the first premise grow a homogeneous clause until it is full. Choosing the second premise starts again from an opposite-sign singleton. Only branches still unresolved at depth $t$ require completion. Thus the large masses in the following calculation belong to the two homogeneous clauses. The mixed clauses arise from the final completions.

Let $e_D$ be the unit mass at a full clause $D$. The fair laws $q_t(C)$ satisfy
\begin{align}
 q_0(C)&=2^{-(n-|C|)}\sum_{D\supseteq C}e_D,\label{eq:qzero}\\
 q_t(C)&=e_C && (|C|=n),\label{eq:qfull}\\
 q_t(C)&=\tfrac12q_{t-1}(C\cup\{e(C)x_{j(C)}\})
       +\tfrac12q_{t-1}(\{-e(C)x_{j(C)}\}) && (|C|<n).\label{eq:qrec}
\end{align}
These recurrences determine all clause masses by rational arithmetic.

\Needspace{15\baselineskip}
\begin{theorem}\label{thm:counterexample}
The finite resolution refutation $S_{22}(\varnothing)$ of $\mathcal F_3$ satisfies $J_{\mathcal F_3}(p)>61/25>1+\sqrt2$. Thus the universal bound in Conjecture~4.4 of \cite{Kunisky2021} fails for this refutation.
\end{theorem}
\begin{proof}\label{pr:finite}
Take $n=3$, $t=22$, and $C=\varnothing$. In the table, a sign string records the literals of $x_1,x_2,x_3$ in order.
\begin{center}
\begin{tabular}{cr@{\qquad}cr}
\toprule
Clause & $2^{24}p_C$ & Clause & $2^{24}p_C$\\
\midrule
$+++$ & $8313583$ & $---$ & $8313583$\\
$++-$ & $33553$   & $--+$ & $33553$\\
$+--$ & $17711$   & $-++$ & $17711$\\
$+-+$ & $23761$   & $-+-$ & $23761$\\
\bottomrule
\end{tabular}
\end{center}
The entries sum to $2^{24}$. Since all three variables occur in every clause, \eqref{eq:fullJ} gives
\begin{equation}\label{eq:smallvalue}
 J_{\mathcal F_3}(p)=
 \frac{8192}{\sqrt{8313583}+\sqrt{33553}+\sqrt{17711}+\sqrt{23761}}.
\end{equation}
The four radicals in its denominator are strictly less than $2884$, $184$, $134$, and $155$, respectively. Therefore
\begin{equation}\label{eq:smallbound}
 J_{\mathcal F_3}(p)>\frac{8192}{3357}>\frac{61}{25}>\cstar.
\end{equation}
The middle inequality follows from $8192\cdot25-3357\cdot61=23$, and the last from $(36/25)^2>2$.
\end{proof}

The value in \eqref{eq:smallvalue} lies between $2.442651$ and $2.442652$ by bounding each radical between consecutive multiples of $10^{-6}$ by squaring. Section~\ref{sec:certificates} records the size of the shared proof graph.

\section{Concentration on one prescribed input clause}\label{sec:concentration}
The symmetric construction favours two full clauses. To reach the supremum $n+1$, we must concentrate on just one. Fix $n\ge3$ and take
\[
 C_+=\{x_1,\ldots,x_n\}
\]
as the target. We impose two conditions on the rule. $C_+$ must be the only full clause it produces, and every proper clause must have a short route to $C_+$. Then each unresolved branch has another opportunity to reach the target. The freedom to split the nonpivot literals lets us arrange both properties.

\Needspace{12\baselineskip}
For a proper clause $C$, choose the least missing variable $j$. The following table specifies a positive-pivot premise $A$ and a negative-pivot premise $B$ whose resolvent is $C$:
\begin{equation}\label{eq:concentrating-rules}
\begin{array}{c|c|c}
\text{condition on }C&A&B\\ \hline
C=\varnothing\text{ or every literal of }C\text{ is positive}
  &C\cup\{x_j\}&\{\neg x_j\}\\[2pt]
C=\{\neg x_i\}
  &\{x_j\}&\{\neg x_i,\neg x_j\}\\[2pt]
|C|\ge2\text{ and }C\text{ has a negative literal}
  &\{\ell,x_j\}&(C\setminus\{\ell\})\cup\{\neg x_j\}
\end{array}
\end{equation}
In the last row, choose for $\ell$ the positive literal of least variable index if one is present. Otherwise choose the literal of least variable index. Thus $A$ keeps a positive literal whenever possible. A negative clause first produces a mixed pair, from which the next positive-premise choice produces a positive pair. Positive clauses then grow towards $C_+$.

\begin{lemma}\label{lem:proper}
Every inference in \eqref{eq:concentrating-rules} is an ordinary resolution inference. Each premise is either proper or equal to $C_+$. Starting from any proper clause, repeatedly choosing the positive-pivot premise reaches $C_+$ in at most $n$ steps.
\end{lemma}
\begin{proof}
The pivot variable is absent from $C$, so no premise contains a complementary pair. In the last row, the nonpivot parts are $\{\ell\}$ and $C\setminus\{\ell\}$, whose union is $C$. The other rows also resolve to $C$.

In the first row, the second premise has width one, and the first is either proper or the positive full clause. In the second row, the premises have widths one and two, both proper because $n\ge3$. In the last row their widths are two and $|C|$, again proper.

From a positive clause, positive-premise choices append positive literals until $C_+$ is reached. From the empty clause or a negative singleton, the first such choice gives a positive singleton, leaving at most $n-1$ further steps. From a mixed clause, one such choice gives a positive pair. From a negative clause of width at least two, one choice gives a mixed pair, and a second gives a positive pair. The last case takes at most $2+(n-2)=n$ steps in total.
\end{proof}

For an integer $N\ge0$, apply these rules for at most $N$ steps along each branch. A branch reaching $C_+$ stops at that input clause. At the depth limit, complete the current proper clause by \eqref{eq:qzero}'s ordinary completion proof. Denote the resulting refutation of the empty clause by $T_{n,N}$. Finiteness and validity follow as in Lemma~\ref{lem:symmetricvalid}.

\begin{theorem}\label{thm:concentration}
Let $p^{(n,N)}$ be the fair input-clause law of $T_{n,N}$, and set
\[
 \varepsilon_{n,N}=1-p^{(n,N)}_{C_+}.
\]
Then
\begin{equation}\label{eq:absorption}
 0\le\varepsilon_{n,N}\le
 \left(1-2^{-n}\right)^{\lfloor N/n\rfloor}.
\end{equation}
Consequently,
\begin{equation}\label{eq:concentration-bound}
 J_{\mathcal F_n}(p^{(n,N)})
 \ge \frac{n+1}{1+\sqrt{(2^n-1)\varepsilon_{n,N}}}
 \longrightarrow n+1.
\end{equation}
The same conclusion holds with any prescribed full clause in place of $C_+$.
\end{theorem}
\begin{proof}\label{pr:concentration}
Before the depth limit, the only input clause at which the process can stop is $C_+$. By Lemma~\ref{lem:proper}, conditional on any unresolved state, choosing the positive premise for the next $n$ choices forces absorption. That event has probability $2^{-n}$. Applying this conditional bound successively to disjoint blocks gives \eqref{eq:absorption}. Completion at the depth limit can only add mass to $C_+$.

For the square-root denominator, Cauchy--Schwarz gives
\[
 \sum_C\sqrt{p_C}
 =\sqrt{1-\varepsilon_{n,N}}+
     \sum_{C\ne C_+}\sqrt{p_C}
 \le 1+\sqrt{(2^n-1)\varepsilon_{n,N}}.
\]
This proves \eqref{eq:concentration-bound}. Relabelling each variable by itself or its negation sends $C_+$ to any prescribed $C_*$ and preserves the resolution rule and all fair branch probabilities.
\end{proof}

For every probability vector, $\sum_C\sqrt{p_C}\ge\sum_Cp_C=1$. Therefore \eqref{eq:fullJ} never exceeds $n+1$. Every input clause of $\mathcal F_n$ must occur in any finite refutation. Otherwise the used clauses would form a satisfiable proper subformula. Thus all its fair masses are positive, making the inequality strict for each finite refutation. Together with Theorem~\ref{thm:concentration}, this proves the exact supremum $n+1$.

Section~\ref{app:lowdim} proves the one- and two-variable values in Theorem~\ref{thm:main}.

\section{Routing a single consistent assignment}\label{sec:routing}
The operation illustrated in Figure~\ref{fig:repeated-pivot} suggests retaining the value of a variable after its literal disappears. A single assignment then directs every query of that variable. Every clause visited along the path is false under the assignment.

Fix an assignment $X\in\{-1,1\}^n$, where $1$ means true. Start at the empty clause. At a node resolving $x_j$, choose the premise containing $x_j$ when $X_j=-1$, and the premise containing $\neg x_j$ when $X_j=1$. If the current clause is false under $X$, all its literals are false. The nonpivot literals of either premise form a subset of the current clause, and the selected pivot literal is false. The chosen premise is therefore false. Induction proves that the final input clause is falsified by $X$.

Let $r_C(T)$ be the resulting input-clause distribution when $X$ is uniform on $\{-1,1\}^n$. Equivalently, sample a variable's value the first time that variable is resolved, retain that value, and use it at every later occurrence.

At a first query, either value has probability $1/2$. At a repeated query, the consistent choice is forced. Each consistent repetition therefore replaces a fair factor $1/2$ by one, while an inconsistent repetition makes the path impossible. The following likelihood records both effects.

\begin{theorem}\label{thm:routing}
For a leaf occurrence $\ell$, let $d_\ell$ be its depth and $q_\ell$ the number of distinct pivot variables on its root-to-leaf path. Let $\chi_\ell$ be one if the branch choices on that path impose consistent values on repeated pivots, and zero otherwise. Then
\begin{equation}\label{eq:likelihood}
 r_\ell=\chi_\ell 2^{-q_\ell}
       =\bigl(\chi_\ell 2^{d_\ell-q_\ell}\bigr)p_\ell.
\end{equation}
The clause law satisfies
\begin{equation}\label{eq:capacity}
 r_C\le2^{-|C|},\qquad \sum_Cr_C=1.
\end{equation}
If no pivot is repeated along a root-to-leaf path, then $r_\ell=p_\ell$ for every leaf occurrence. For every refutation of $\mathcal F_n$, regular or irregular,
\begin{equation}\label{eq:rfull}
 r_C=2^{-n}\qquad(C\in\mathcal F_n).
\end{equation}
\end{theorem}
\begin{proof}\label{pr:routing}
A consistent path fixes exactly one value for each of its $q_\ell$ distinct queried variables. The uniform probability of these conditions is $2^{-q_\ell}$. An inconsistent path is impossible. This proves \eqref{eq:likelihood}.

Every assignment follows exactly one path, so the occurrence probabilities sum to one. The routing invariant proves that the event of reaching clause $C$ is contained in the event that $C$ is false. The latter event has probability $2^{-|C|}$, giving \eqref{eq:capacity}. In a regular proof, the queried variables are distinct on each path, so $q_\ell=d_\ell$ and $\chi_\ell=1$.

For $\mathcal F_n$, each assignment falsifies exactly one input clause. The routing invariant forces that clause to be the terminal label. Each full clause is falsified by exactly one of the $2^n$ assignments, proving \eqref{eq:rfull} independently of the proof.
\end{proof}

An immediate extension identifies the law whenever the falsifying sets of the input clauses form a partition. A formula is \emph{hitting} if no assignment falsifies two distinct clauses. Equivalently, each pair of clauses contains complementary literals~\cite{FilmusEtAl2024,PeitlSzeider2023}.

\begin{corollary}\label{cor:hitting-law}
Let $F$ be an unsatisfiable hitting formula. For every resolution refutation $T$ of $F$, consistent routing of a uniform assignment has clause law
\[
 r_C(T)=2^{-|C|}\qquad(C\in F).
\]
In particular, this law is independent of $T$.
\end{corollary}
\begin{proof}
Unsatisfiability and the hitting property imply that each assignment falsifies exactly one clause. The routing invariant forces that clause to be the terminal label. A clause of width $|C|$ is false on exactly a $2^{-|C|}$ fraction of assignments.
\end{proof}

Applied to the refutations of Theorem~\ref{thm:concentration}, consistent routing gives
\[
 J_{\mathcal F_n}(r)=\frac{n+1}{2^{n/2}}=G(\mathcal F_n).
\]
On these same proofs the fair law concentrates on one clause, while the consistent law is uniform on all $2^n$ clauses. The latter is fixed by the partition of assignments into falsifying sets.

\begin{proposition}[A repetition bound]\label{prop:repeats}
For a refutation of $\mathcal F_n$ let $R$ count repeated queries on the path selected by a single uniform assignment, with each query after the first occurrence of its variable counted once. Then
\[
 \frac{J_{\mathcal F_n}(p)}{G(\mathcal F_n)}
 \le\frac{1}{\mathbb E\,2^{-R/2}}\le 2^{\mathbb E R/2}.
\]
\end{proposition}
\begin{proof}
For each full clause $C$, its unique falsifying assignment reaches a leaf labelled $C$. Every variable must occur on this path, since the leaf fixes all $n$ bits. Write $R_C$ for the number of repetitions. This one leaf contributes $2^{-n-R_C}$ to $p_C$. Summing square roots gives
$\sum_C\sqrt{p_C}\ge2^{n/2}\mathbb E\,2^{-R/2}$. Apply \eqref{eq:fullJ}, Proposition~\ref{prop:fulloptimum} and Jensen's inequality.
\end{proof}
Thus a loss of a factor $L$ requires at least $2\log_2 L$ repeated queries on average, measured under the assignment law.
\section{Choosing the transition probabilities}\label{sec:flows}
Consistent routing derives a clause law from assignments. We now prescribe the clause law itself and realize it by changing the transition probabilities on a fixed proof. Sending the desired mass to each input clause as a flow gives a local kernel, even when the proof has shared subproofs.

Represent a finite refutation by a directed acyclic graph whose edges lead from each conclusion to its two premises. Assume that every clause of $F$ occurs as an input leaf reachable from the root. This assumption holds automatically for every refutation of a minimally unsatisfiable formula.

\begin{theorem}\label{thm:flows}
For every rational probability vector $q=(q_C:C\in F)$, a rational transition kernel on the given proof graph can be constructed so that its terminal input-clause law is exactly $q$. The construction takes polynomial time in the graph size and the binary length of $q$. Zero and one transition probabilities are allowed.

Consequently, for every rational dual vector $\mu_C\ge0$ with $\sum_C\mu_C=1$, there is such a kernel whose square-root clause weights \eqref{eq:rootweights} are exactly $\mu$.
\end{theorem}
\begin{proof}
For each input clause $C$, select one occurrence and one directed path from the root to that occurrence. Send flow $q_C$ down that path. Adding these path flows gives a nonnegative flow of value one. Every internal node has equal incoming and outgoing flow. If its incoming flow is positive, set its transition probabilities to the two outgoing flows divided by the incoming flow. At a zero-flow node use any probabilities summing to one.

A topological induction shows that the probability of reaching each node equals its incoming flow. Thus the chosen leaf for $C$ receives total mass $q_C$, and every other leaf receives zero. A spanning search chooses the paths using only the graph. Summing and dividing rational flows has polynomial bit complexity.

For the final claim, set
\begin{equation}\label{eq:weightsflow}
 q_C=\frac{\mu_C^2}{\sum_D\mu_D^2}.
\end{equation}
All values in \eqref{eq:weightsflow} are rational. Since $\mu_C\ge0$ and $\sum_C\mu_C=1$,
\[
 \frac{\sqrt{q_C}}{\sum_D\sqrt{q_D}}
 =\frac{\mu_C}{\sum_D\mu_D}=\mu_C.
\]
Apply the first part of the theorem to $q$.
\end{proof}

At a shared node, the local kernel distributes the total arriving mass in the proportions specified by the outgoing flows. Conservation therefore preserves the terminal marginal when paths merge. This is why the construction can work directly on the proof graph.

\begin{corollary}\label{cor:flowopt}
For a fixed proof containing every input clause, the infimum of $J_F(q)$ over rational transition kernels equals $G(F)$.
\end{corollary}
\begin{proof}
Every terminal law defines a feasible dual vector by \eqref{eq:rootweights}, so its objective is at least the dual optimum. Conversely, Theorem~\ref{thm:flows} realizes every rational dual vector. Rational probability vectors are dense in the simplex, and $D_F$ is continuous. Use the primal--dual identity \eqref{eq:normalization-duality}.
\end{proof}

For the explicit proof $S_{22}(\varnothing)$, prescribing $\mu_C=1/8$ gives $q_C=1/8$ and realizes the optimal value $\sqrt2$ on the same $215$-node graph. The proof, input formula, and all resolution inferences are unchanged. The path construction gives all edge probabilities as ratios of integers.

\section{One and two variables}\label{app:lowdim}
The construction uses $n\ge3$ because the pair of literals to which it returns must still be proper. On two variables a pair is already an input clause. A local averaging bound then prevents any one clause from receiving more than half the fair mass.

For $n=1$, the only possible non-tautological refutation is the inference from the two unit clauses to the empty clause. Its fair masses are $1/2,1/2$, giving $\sqrt2$.

For $n=2$, fix a target full clause $C_*$. Define $h$ on all non-tautological clauses by
\[
 h(\varnothing)=\frac12,\qquad
 h(\{\ell\})=
 \begin{cases}2/3,&\ell\in C_*,\\1/3,&\ell\notin C_*,\end{cases}
 \qquad
 h(C)=\mathbf1_{\{C=C_*\}}\quad(|C|=2).
\]

\begin{lemma}\label{lem:two}
At every ordinary resolution inference on two variables, the average of the two premise values of $h$ is at most the conclusion value. Hence $p_{C_*}(T)\le1/2$ for every refutation of $\mathcal F_2$.
\end{lemma}
\begin{proof}
At the empty clause, the two premises are opposite units, with average $(2/3+1/3)/2=1/2$. At a unit clause, resolve the other variable. Its sole nonpivot literal can occur in the first premise, the second premise, or both. If the unit agrees with $C_*$, the largest average is $(1+1/3)/2=2/3$. If it disagrees, the largest average is $(0+2/3)/2=1/3$. This exhausts the possible inferences. Averaging the local inequalities through the finite tree bounds the expected terminal indicator by $h(\varnothing)$.
\end{proof}
Since each $p_C\le1/2$, we have $\sqrt{p_C}\ge\sqrt2\,p_C$, and hence $\sum_C\sqrt{p_C}\ge\sqrt2$. Thus $J_{\mathcal F_2}(p)\le3/\sqrt2$.

The symmetric construction $S_N(\varnothing)$ on two variables, for $N\ge1$, has homogeneous-clause masses $1/2-2^{-(N+1)}$ and the other two masses $2^{-(N+1)}$. This follows by conditioning on the first growth step after the root. The unresolved unit state survives each subsequent step with probability $1/2$. Its certificate tends to $3/\sqrt2$, completing the proof of Theorem~\ref{thm:main}.
\section{Finite calculations}\label{sec:certificates}
To reproduce the counts, store each distinct recursive state (clause, remaining steps) once, store each completion by clause, and merge identical input leaves. For an internal state on the last step, call the completion directly when the remaining budget becomes zero. Each node records its clause, pivot and two premises. Reusing a premise corresponds to copying its subtree. Checking the inferences and propagating rational probabilities verifies the certificate. Depth counts give the equivalent sum in \eqref{eq:fair}.

For $S_{22}(\varnothing)$, the graph has $215$ nodes. Its unfolding has $441783$ vertices, $220892$ leaves and depth $24$. Probability propagation, \eqref{eq:qrec} and depth counts give the same clause masses. An independent traversal verifies \eqref{eq:smallbound} by integer arithmetic.

Table~\ref{tab:certificates} records further finite instances of the concentration construction. The interval endpoints are rationals with denominator $10^6$. The general convergence follows from Theorem~\ref{thm:concentration}.
\begin{table}[htbp]
\centering
\caption{Finite concentration certificates. Stored size refers to the shared proof graph.}
\label{tab:certificates}
\begin{tabular}{rrrrl}
\toprule
$n$ & $N$ & Stored nodes & Depth & Certificate interval\\
\midrule
3 & 32 & 425 & 34 & $(2.430276,2.430277)$\\
3 & 96 & 1321 & 98 & $(3.822097,3.822098)$\\
4 & 256 & 4591 & 259 & $(4.836670,4.836671)$\\
5 & 768 & 16905 & 772 & $(5.955532,5.955533)$\\
\bottomrule
\end{tabular}
\end{table}

\section{Choosing the refutation}
Kunisky~\cite[p.~16]{Kunisky2021} distinguished the universal assertion from a choice of proof. A transition kernel can implement any dual vector by Theorem~\ref{thm:flows}, but independent fair choices impose arithmetic and structural constraints on its realization.
\begin{question}
Does every minimally unsatisfiable formula $F$ admit a finite ordinary resolution refutation $T$ for which $J_F(p(T))<1+\sqrt2$?
\end{question}


\begin{thebibliography}{99}
\bibitem{FilmusEtAl2024}
Yuval Filmus, Edward~A. Hirsch, Artur Riazanov, Alexander Smal, and Marc
  Vinyals, \emph{Proving unsatisfiability with hitting formulas}, 15th
  Innovations in Theoretical Computer Science Conference (ITCS 2024), Leibniz
  International Proceedings in Informatics, vol. 287, Schloss
  Dagstuhl--Leibniz-Zentrum f{\"u}r Informatik, 2024, pp.~48:1--48:20.

\bibitem{Kunisky2021}
Dmitriy Kunisky, \emph{The discrepancy of unsatisfiable matrices and a lower
  bound for the {Koml\'os} conjecture constant}, 2021, \arxiv{2111.02974v1}, 4
  November 2021. Version used for Lemma 4.2 and Conjecture 4.4.

\bibitem{Kunisky2023}
Dmitriy Kunisky, \emph{The discrepancy of unsatisfiable matrices and a lower bound for
  the {Koml\'os} conjecture constant}, SIAM J. Discrete Math. \textbf{37}
  (2023), no.~2, 586--603.

\bibitem{PeitlSzeider2023}
Tom{\'a}{\v s} Peitl and Stefan Szeider, \emph{Are hitting formulas hard for
  resolution?}, Discrete Appl. Math. \textbf{337} (2023), 173--184.

\bibitem{Zhang} Yongxian Zhang, \emph{An unbounded counterexample to Kunisky's effective-depth certificate}, Zenodo, v1.0.0, 2026, \href{https://doi.org/10.5281/zenodo.24566237}{doi:10.5281/zenodo.24566237}.

\end{thebibliography}
\end{document}